\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\C}{\mathbb{C}}

\usepackage{tikz}
\hypersetup{pdftitle={Measurement Depth and Port Counts for Exact Quantum Transmission},pdfauthor={Yangcheng Li},pdfdisplaydoctitle=true}

\title{\vspace{-1.5em}\bfseries Measurement Depth and Port Counts for Exact Quantum Transmission}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle\thispagestyle{plain}\vspace{-1em}
\begin{abstract}
How many potential outputs can be saved by an additional destructive measurement? A circuit consumes the unknown input, measures selected registers of a prepared resource, and returns one untouched register without a correction. For a qubit we prove that the minimum at three rounds is six ports, and four rounds attain the absolute minimum of five. For a qutrit the minimum is eleven ports and the least depth at that size is five. In every dimension $d\ge3$ at least $d^2+2$ ports are necessary at any finite depth. We characterize finite-depth transmission by a recursion on positive extensions. Without a prescribed depth, $N$ ports require at most $N-1$ rounds whenever transmission is possible, and the feasibility test reduces to rational semidefinite constraints with blocks of order at most $d$. For fixed depth and dimension a separate formulation has polynomial size in the number of ports. The qutrit depth threshold follows from exact primal and dual certificates.
\end{abstract}
\noindent\textbf{Keywords}\enspace quantum transmission, adaptive measurements, port-based teleportation, Schur--Weyl duality

\section{Introduction}
Standard port-based teleportation (PBT) leaves the receiver a choice of outputs \cite{ih9,ih09}. A finite bank in this model cannot give exact transmission with certainty \cite{pitalua,stud,christandl13}. A different task arises if an outcome can determine which potential outputs are consumed by a later measurement. Even two destructive measurements suffice for exact transmission in this setting \cite{qr}. Here we ask how the minimum size of the bank changes as the number of measurements increases.

A round in this paper belongs to a single transmission. Entanglement recycling \cite{recycle,kopszak} concerns successive inputs, and multi-port protocols \cite{multi} transmit several systems. We impose no separation between laboratories. The resource and the joint measurements may be large. We optimize the number of possible outputs for a prescribed adaptive depth, independently of gate complexity \cite{wills,grinko}. The returned system itself never undergoes a measurement.

The first step is to replace a measurement tree by an equivalent recursion on states. This specializes the positive-operator description of sequential networks \cite{comb} to an output that can change from branch to branch. After symmetrization we can work with the same unitary and permutation representations that appear in PBT \cite{stud,optpbt9,gt}. A moment obstruction distinguishes qubits from higher dimensions. For three levels the finite-depth obstruction must also account for coherent superpositions of coupling paths. We give a short construction at the optimal bank size before proving the exact depth threshold.

\section{Transmission model and recursion}\label{sec:certificate14}
The input is a $d$-level register, $d\ge2$. All systems are finite dimensional over $\C$. A resource independent of the input supplies a bank of $N$ distinct $d$-level output registers (ports) and any finite auxiliaries. The first measurement consumes the input and part of the resource. A destructive POVM with effects $M_j$ on $X$ leaves only a classical record and the subnormalized state $\Tr_X[(M_j\otimes I)\rho_{XY}]$ on $Y$. The choice of each subsequent POVM, including its measured registers, may depend on earlier records. A whole unmeasured port is returned in its original basis. No correction acts on it. Routing, classical processing and discarding are free. We count all possible output wires across the tree, excluding auxiliaries that can never be returned. We do not permit a bypass or a new factorization of a wire. A round may contain an arbitrary joint POVM. All outcome sets are finite.

Write $\tau_d=I/d$, $|\Phi_d\rangle=d^{-1/2}\sum_a|aa\rangle$ and $\Phi_d=|\Phi_d\rangle\langle\Phi_d|$. A reference $R$ is inaccessible. Testing the input on half of $\Phi_d$ characterizes the channel \cite{choi}. In an exact identity protocol each positive-probability fine branch must return a multiple of $\Phi_d$, since their sum has rank one. Hence independent random choices may be fixed before the experiment. An active port is one returned with positive probability on this test. A quantum instrument is a finite list of completely positive maps whose sum preserves trace.

Additional measurements can save output ports even when arbitrarily large auxiliary systems are free. Let $N_b(d)$ be the minimum bank size for identity transmission with at most $b$ successive destructive measurements. The first consumes the input. Each subsequent measurement may consume any ports still present, as specified by the earlier records. Only a surviving wire can be returned. The bank is fixed at the start and auxiliaries that can never be returned do not count. Set $N_b(d)=\infty$ if no finite bank works.

\begin{theorem}[Exact depth dependence for a qubit]\label{thm:depth15}
For every finite $b\ge1$ and $d\ge2$ one has $N_b(d)\ge d^2+1$. For a qubit, including the two-round result of \cite[Theorem~6]{qr},
\begin{equation}\label{eq:depth15}
 N_1(2)=\infty,\qquad N_2(2)=7,\qquad N_3(2)=6,\qquad
 N_b(2)=5\quad (b\ge4).
\end{equation}
The finite upper bounds hold for every instrument with qubit output. At each of the three finite costs one can fix the entire resource and all measurements after the first independently of the target instrument.
\end{theorem}

The key constraint is the amount of correlation that can be removed when a measurement consumes several candidate wires together. At the absolute minimum of five ports, every port set aside before the last choice must have zero singlet probability with the reference at that step. Three rounds would require this for a group of at least two such wires at once. Four rounds allow them to be set aside one by one.

\subsection{A recursive marginal criterion}

For a nonempty set $P$ of ports let $\mathcal C_0(P)$ be the ray generated by $\Phi_{Rp}$ if $P=\{p\}$, and $\{0\}$ otherwise. For $b\ge1$ let $X\in\mathcal C_b(P)$ if
\begin{equation}\label{eq:tree15}
 X=\sum_i X_i,\qquad X_i\succeq0,\qquad
 \Tr_{O_{P\setminus S_i}}X_i\in\mathcal C_{b-1}(S_i),
 \qquad \varnothing\ne S_i\subseteq P ,
\end{equation}
with a finite sum on $RO_P$. These cones are convex, increase with $b$ and have $X_R=(\Tr X)\tau_d$, by induction. Components with the same $S_i$ can be combined. For one port the cone remains the Bell ray at every depth.

\begin{lemma}[Successive choices of surviving wires]\label{lem:tree15}
A bank of $N$ ports transmits in at most $b\ge1$ rounds precisely when $\tau_d\otimes\Sigma\in\mathcal C_b([N])$ for some density operator $\Sigma$. Any such certificate also implements arbitrary instruments with the same output system by changing only the first measurement.
\end{lemma}
\begin{proof}
\emph{Necessity.} Refine to a tree of classical histories. Independent random choices can be sampled in advance for all histories and fixed on a probability-one set of exact trees, by positivity of the Bell test. Parallel measurements without intervening feedback are one joint POVM. Pad an early return by one-outcome measurements on disposable registers, keeping the selected port. Ignore zero-probability histories, which have zero Choi operator.

At a history $h$ just before its measurement, let $P_h$ contain the ports returned by some positive-probability descendant. No port in $P_h$ is measured at this node, since the measured systems are fixed before the outcome and cannot subsequently be returned. In particular any port consumed with the input can instead be counted as an auxiliary. At the root one may include unused padding ports, supplying idle replacements if necessary. For outcome $i$, the next candidate set $S_i\subseteq P_h$ is decided by the entire continuation tree below $hi$. At a terminal outcome it consists of the selected port. Siblings may have overlapping or identical candidate sets.

Let $X_h$ be the unnormalized marginal on $RO_{P_h}$ before this measurement, and $X_i$ the marginal on the \emph{same} registers after outcome $i$, including the history probability. POVM completeness gives $\sum_i X_i=X_h$. Only now trace out $P_h\setminus S_i$ to get the next marginal. This is bookkeeping: the omitted systems can still be used jointly with any other auxiliary in later measurements. No conditional independence or purification assumption is made here. The terminal marginals are multiples of $\Phi$ by positivity and rank one. Backward induction gives \eqref{eq:tree15} from the product root, including nodes that eliminate no port.

\emph{Sufficiency.} At each nonzero node divide $X$ and all its summands by the same trace $\Tr X$, so below $\Tr X=1$. Start with a purification of $X$, where the purifying registers are available for measurement. Take a purification $\theta_i$ of each subnormalized $X_i$ on $RO_PE$, using a common sufficiently large $E$. Averaging the conjugates $\theta_{it}$ by shifts and phases on $E$ gives
\[
 (\dim E)^{-2}\sum_{i,t}\theta_{it}=X\otimes\tau_E .
\]
Supply a fresh maximally entangled pair on $E$ and a copy of $E$. Measure the old purifying registers and the copy to realize this ensemble \cite{hjw14}. Explicitly, for $\rho=\sum D_j$ on the retained side of a pure state, use effects $(\rho^{-1/2}D_j\rho^{-1/2})^{\mathsf T}$ in matched Schmidt bases on the other side. Take the inverse on the support and add the unused complement to one effect. Contraction gives each $D_j$ exactly. After outcome $(i,t)$, the registers $E$ and $O_{P\setminus S_i}$ purify the required marginal on $RO_{S_i}$, up to its known normalization. They are available for the next measurement. The last step can steer the $X_i$ directly. All pairs may be prepared in advance. At the root the input and a purifying half of $\Sigma$ form the old purifying registers. Inductively, the next normalized marginal is independent of $t$ and the next purifying basis may depend on $(i,t)$. The Schmidt-basis choice is absorbed into the next POVM. No rotation of a surviving port is needed. Each link uses one measurement, and all extra pairs for the finite tree can be placed in the initial resource. Thus the construction preserves the round budget, though it need not preserve an outcome count or auxiliary dimension.

For an instrument $(\Lambda_j)$ with this output dimension replace each first effect $Q_i$ by $(\Lambda_j^*\otimes\id)(Q_i)$ with labels $(j,i)$, where the star denotes the trace adjoint. These effects are positive and sum to the identity. Trace duality gives precisely the branch obtained by formally applying $\Lambda_j$ before identity transmission. Only the effects are implemented. The argument holds in the presence of a reference and generalizes the two-round construction of \cite{qr}.
\end{proof}

\begin{corollary}[A finite test for arbitrary finite depth]\label{cor:chain15}
For $N\ge2$, if transmission with $N$ ports is possible at any finite depth, it is possible in at most $N-1$ rounds. Equivalently, write $\mathcal T_m$ for permutation averaging on $m$ ports. One needs density operators $Y_m$ on $R$ and $m$ ports for $2\le m\le N$ satisfying
\begin{equation}\label{eq:chain15}
 \rho_1=\Phi_{RO_1},\qquad
 \Tr_{O_m}Y_m=\rho_{m-1},\qquad
 \rho_m=\mathcal T_m(Y_m),\qquad
 \rho_N=\tau_d\otimes\Sigma .
\end{equation}
\end{corollary}
\begin{proof}
The chain suffices by applying \eqref{eq:tree15} once per link. Conversely, put $\mathcal C_\infty(P)=\bigcup_b\mathcal C_b(P)$. This is a convex cone closed under positive extensions to more ports by a single-term use of \eqref{eq:tree15}. Average a feasible root over permutations. At any permutation-invariant $\rho_m$ in this cone with $m>1$, expand terms retaining all ports until every nonzero term retains a proper subset. This terminates because the given depth is finite. For each term move one excluded port to position $m$ and average over the other $m-1$ positions. Sum these operators to give $Y_m$. Its full permutation average is still $\rho_m$. Its marginal on the first $m-1$ ports and $R$ belongs to $\mathcal C_\infty([m-1])$ by the extension property and convexity. This marginal is permutation invariant, so the argument iterates down to the Bell ray. This reduction concerns the union over finite depths. It need not preserve the depth of a particular tree.
\end{proof}

For $G_P=\sum_{p\in P}\Phi_{RO_p}$, with spectator identities understood, every $X\in\mathcal C_b(P)$ with $|P|\ge2$ satisfies
\begin{equation}\label{eq:treebound15}
 \Tr(G_P X)\ge (1+d^{-2})\Tr X .
\end{equation}
Indeed, if $S_i$ is a singleton, purity factors $X_i$ and gives normalized score $1+(|P|-1)/d^2$. Otherwise induction applies to $S_i$, and the discarded terms are positive. This starts with the zero cone for $b=0$. One port alone cannot have the product mean. The root score $N/d^2$ therefore gives $N\ge d^2+1$.

For one round, a normalized state in $\mathcal C_1(P)$ has score exactly $1+(|P|-1)/d^2$, strictly above the product score for $d>1$. Thus $N_1(d)=\infty$.

\section{The qubit depth threshold}
For qubits change the reference basis to turn the Bell pair into the singlet. Write $\mathbf r$ for its reference spin and use bold capital letters for sums of port spins in units $\hbar=1$. The singlet projector is $I/4-\mathbf r\cdot\mathbf s$ for a port spin $\mathbf s$. A state invariant under collective rotations and permutations of the ports is scalar on each coupled sector with port spin $J$ and total spin $t$ \cite{schur14,fh15}. Such a state factors with the mixed reference exactly when its masses at each $J$ obey
\begin{equation}\label{eq:ratio14}
 p(J,J+1/2):p(J,J-1/2)=(J+1):J,
\end{equation}
by the dimensions $2t+1$. At $J=0$ only the upper choice occurs. A sector of zero total mass imposes no constraint.

\subsection{Why five ports require four rounds}

In a node with $m>2$ qubits attaining equality in \eqref{eq:treebound15}, every nonzero term retains at least two candidates, attains equality on the retained set, and has zero singlet probability on $R$ with each excluded qubit. Consequently $R$ and the excluded qubits $H$ are supported on their symmetric subspace. The transpositions with $R$ generate its permutation group. If $u=|H|$, the spin $\mathbf B=\mathbf r+\mathbf H$ there is $B=(u+1)/2$ and $\mathbf r$ compresses to $\mathbf B/(u+1)$.

Suppose first that the retained two qubits have a marginal in $\mathcal C_1$ and let $\mathbf P$ denote their spin. A singlet with one of them factors from the other. Thus $RP$ has spin $1/2$, while the probabilities for $P$ to have spin $\ell=0,1$ are $1/4,3/4$. This holds also for an arbitrary spectator state since one qubit is maximally mixed on tracing $R$. In the $\ell=1$ block, $\mathbf r\cdot\mathbf P$ has expectation $-1$. Symmetry on $RH$ requires
\[
 -1\ \ge\ -\frac{B+1}{u+1}\qquad (u\ge1),
\]
by the least eigenvalue of $\mathbf B\cdot\mathbf P$ for spins $B,1$. Hence $u\le1$. At $u=1$ equality forces total spin zero in this block. The other block has total spin one from $RH$ alone. In both blocks the spin of the three ports is $1/2$, by coupling the reference to the port spin in the first block and by $\ell=0$ in the second. Conditioning on $\ell$ here preserves the $RH$ symmetry and the prescribed $RP$ spin.

Now suppose the root had five ports and three rounds. The product mean attains equality in \eqref{eq:treebound15}. A nonzero first term retains $m\ge2$ ports with a marginal in $\mathcal C_2$. If $m=2$, its marginal belongs to $\mathcal C_1$ as well. Indeed on two ports every decomposition in \eqref{eq:tree15} either selects a singleton or retains both, so the cone stabilizes at one round. The preceding argument excludes dropping three ports. If $m>2$, the next decomposition must retain exactly two ports since $\mathcal C_1$ on $k$ ports has normalized score $1+(k-1)/4$. The same argument gives $m\le3$. At $m=3$ it also forces the three-port spin to be $1/2$ in every component and hence in their sum. The score $5/4$ on these three implies $\langle\mathbf r\cdot\mathbf P\rangle=3/4-5/4=-1/2$, now with $\mathbf P$ the three-port spin. But the two ports excluded at the root give $B=3/2$ and
\[
 \langle\mathbf r\cdot\mathbf P\rangle
 =\langle\mathbf B\cdot\mathbf P\rangle/3
 \ge-5/12 .
\]
This contradiction proves $N_3(2)\ge6$.

\subsection{Two explicit chains of extensions}

Write $[J,t]_m$ for the trace-one projector on port spin $J$ and total spin $t$ including $R$ on $m$ ports. Joint rotation and port permutation invariance characterize a mixture of these projectors by its weights. We work backwards from the singlet. To pass from $k$ to $m>k$ ports in one step, extend a state $\rho_k$ on $R$ and the old ports $P$ by $m-k$ new ports $H$, then average over all $m$ port permutations to give $\rho_m$. By \eqref{eq:tree15} this adds one round, with the recent $H$ set aside first in the forward protocol. All extensions below are invariant under joint rotations and permutations within each group. Thus their old marginal is determined by the spins $(\ell,s)$ of $P,RP$, while the permutation average is determined by $(J,t)$ for $PH,RPH$. A specified set of compatible coupled spins denotes the normalized projector including all multiplicities.

\paragraph{Five ports in four measurements.}
The successive states are
\begin{align*}
 \rho_1&=[1/2,0]_1,\\
 \rho_2&=\tfrac14[0,1/2]_2+\tfrac34[1,1/2]_2,\\
 \rho_3&=\tfrac14[1/2,1]_3+\tfrac34[1/2,0]_3,\\
 \rho_4&=\tfrac34[0,1/2]_4+\tfrac14[1,1/2]_4,\\
 \rho_5&=\tfrac34[1/2,1]_5+\tfrac14[1/2,0]_5 .
\end{align*}
First attach a mixed qubit to the singlet. For both $2\to3$ and $4\to5$, put $RH$ in spin one. Couple it to old spin $\ell=0$ or $1$ with the listed old weights to total spin $t=1$ or $0$, respectively. In either case $s=J=1/2$ by spin addition. For $3\to4$, couple the $RH$ triplet to $\ell=1/2$ to give $t=1/2$. Then
\[
 \langle\mathbf r\cdot\mathbf P\rangle=-1/2,\qquad
 \langle\mathbf r\cdot(\mathbf P+\mathbf H)\rangle=-1/4,
\]
since $\mathbf r$ compresses to $\mathbf B/2$ and $\mathbf r\cdot\mathbf H=1/4$ on the triplet. The first value yields probabilities $3/4,1/4$ for $s=0,1$, and the second yields $3/4,1/4$ for $J=0,1$. Thus both marginals agree exactly. Finally \eqref{eq:ratio14} shows that $\rho_5$ is the mixed reference times the normalized spin-$1/2$ projector on the five ports.

\paragraph{Six ports in three measurements.}
Use $\rho_1,\rho_2$ above and then
\begin{align*}
 \eta_4&=\tfrac14[0,1/2]_4+\tfrac12[1,1/2]_4+\tfrac14[1,3/2]_4,\\
 \eta_6&=\tfrac58[0,1/2]_6+\tfrac18[1,1/2]_6+\tfrac14[1,3/2]_6 .
\end{align*}
Both steps add two qubits in spin $h=1$. In each extension give weight $1/4$ to $\ell=0$, $s=1/2$, $t=3/2$. This contributes only $J=1$. The remaining weight $3/4$ has $\ell=h=1$ and $t=1/2$. There are two choices of $s=1/2,3/2$ and two of $J=0,1$. On their two-dimensional coupling space the projector onto $J=0$ is the ray of
\[
 v=\big(\sqrt{1/3},\sqrt{2/3}\big)
\]
in the ordered $s$ basis, choosing phases. Indeed $J=0$ couples $P,H$ to a singlet independently of $R$, so $s$ has probabilities $1/3,2/3$ by dimension. Spin addition is multiplicity-free at each coupling, and the same change of basis acts on every magnetic and permutation copy. Tensor the matrices below with the normalized identity on those copies.

For $2\to4$ take the first $s$ basis vector, so $J=0$ occurs with probability $1/3$. For $4\to6$ use the density matrix
\[
 D=\begin{pmatrix}
 2/3&7/(12\sqrt2)\\[2pt]7/(12\sqrt2)&1/3
 \end{pmatrix},
 \qquad \det D=5/96,\qquad v^*Dv=5/6 .
\]
The diagonal gives exactly the old $\ell=1$ weights of $\eta_4$ after multiplication by $3/4$. The new $J=0$ weight is $(3/4)(5/6)=5/8$. This verifies the two extension steps. The weights of $\eta_6$ satisfy \eqref{eq:ratio14} separately for each $J$, so the mean is again a product. Undo the reference basis change and use Lemma~\ref{lem:tree15}. Together with the one-round obstruction, the two-round value from \cite[Theorem~6]{qr} and the two lower bounds above, this proves Theorem~\ref{thm:depth15}.

\paragraph{Verification in the computational basis.}
The rational check after the end of the \LaTeX{} source constructs the six distinct extensions and checks their partial traces, permutation averages and both product means. To express the last coupling matrix with rational entries, take $Z$ to be the normalized projector on $\ell=h=1,t=1/2,J=0$. If $A$ projects onto $s=1/2$ and $B=I-A$, the required state in this block is
$2AZA+BZB/2+7(AZB+BZA)/8$. This follows from the two components of $v$. The computation uses matrices of size at most $128$ and is independent of the proof by spin addition.

\section{Only a qubit attains the lower bound at finite depth}\label{sec:strict15}

The construction on five ports might suggest that adding more measurements will eventually attain $d^2+1$ in every dimension. Equality in the score bound imposes constraints on higher moments which rule this out.

\begin{theorem}[Strict obstruction in higher dimensions]\label{thm:strict15}
For $d\ge3$ and every finite $b$ one has $N_b(d)\ge d^2+2$.
\end{theorem}

\begin{proof}
Assume the chain \eqref{eq:chain15} exists with $N=d^2+1$. Put
\[
 P_m=\Phi_{RO_m},\qquad A_m=d\sum_{i=1}^m P_i,\qquad
 a_j(m)=\Tr(\rho_m A_m^j).
\]
We suppress tensor identities. The first moment is nondecreasing since $A_m=A_{m-1}+dP_m$ and permutation averaging preserves the moment. The first extension in the chain has $Y_2=\Phi_{RO_1}\otimes\gamma_{O_2}$ by purity, giving
\[
 a_1(2)=d+1/d=N/d=a_1(N),\qquad a_2(2)=d^2+3 .
\]
For the second identity expand $A_2^2$ using $P_1Y_2=Y_2$ and $\Tr(P_2Y_2)=1/d^2$. Thus $P_mY_m=0$ for $3\le m\le N$. Expanding the next two powers gives
\begin{equation}\label{eq:cubic15}
 a_2(m)=a_2(m-1),\qquad
 a_3(m)-a_3(m-1)=d\,\Tr(Y_m A_{m-1}P_m A_{m-1})\ge0 .
\end{equation}
The third moment will force a restriction on how the permutation representation can change along the chain.

We use two support facts repeatedly. If $Y\succeq0$ and $E$ is a projection with $\Tr(EY)=0$, then $EY^{1/2}=0$ by the squared Hilbert--Schmidt norm. In particular a marginal supported on $U$ forces the extension to be supported on $U$ tensored with the extra system. Also, averaging over port permutations preserves the expectation of every operator commuting with those permutations. These facts apply to arbitrary coherences in $Y_m$.

\paragraph{The relevant spectra.}
Let the ports transform by the defining representation of $U(d)$ and $R$ by its dual. Use Schur--Weyl decomposition and the one-box tensor rules \cite{schur14,christandl13}. A port sector of shape $\lambda=(\lambda_1,\ldots,\lambda_d)$, a partition of $m$ padded with zeros, is $V_\lambda\otimes W_\lambda$, where the factors carry $U(d)$ and the permutation group. Adding a port increments one row. Coupling the dual reference to $\lambda$ gives the multiplicity-one choices $\lambda-e_i$, with $e_i$ the $i$th coordinate vector, for which the entries remain weakly decreasing, including a possible last entry $-1$. This follows also by writing the dual as $\bigwedge^{d-1}\C^d\otimes\det^{-1}$: a vertical strip of size $d-1$ in at most $d$ rows omits exactly one row. Thus tied rows permit only the last row of each constant run to be decremented. The case $\lambda_d=0$, $i=d$ is a genuine summand and gives eigenvalue zero below. We retain it in the moment calculation. On each summand indexed by $(\lambda,i)$ we have
\begin{equation}\label{eq:row15}
 A_m=d+\lambda_i-i .
\end{equation}
Here and below a scalar on a sector denotes that scalar times the identity. This is the PBT spectrum \cite{stud,frob}. In fact the dual reference contributes Casimir $d$ and the interaction term in the joint Casimir is $-2A_m$, by expanding the matrix units. Thus the eigenvalue is $(c(\lambda)+d-c(\lambda-e_i))/2$, with $c(\lambda)=\sum_i\lambda_i(\lambda_i+d+1-2i)$. Likewise, the Casimir of the ports is $mdI+2\sum_{i<j} F_{ij}$, with swaps $F_{ij}$. Direct contraction gives
\begin{equation}\label{eq:casimir15}
 \frac1d\Tr_R A_m^2=mI+\frac2d\sum_{i<j}F_{ij}
 =\frac{c(\lambda)}d\qquad\text{on the port sector }\lambda .
\end{equation}

\paragraph{The last two extensions.}
At the product end, \eqref{eq:casimir15} and $a_2(N)=d^2+3$ force all ports into the single shape
\[
 L=(d+1,d,\ldots,d).
\]
Indeed $c(L)=d^3+3d$ is the unique minimum. Moving one box from the last longest row to the first shortest row whenever the lengths differ by at least two strictly decreases $c$. In fact the decrease for a move from row $i$ to row $j>i$ is $2(\lambda_i-\lambda_j+j-i-1)>0$. The only balanced partition of $d^2+1$ in $d$ padded rows is $L$. This argument uses only the sector weights of $\Sigma$, with no assumption on its eigenvectors. Permutation averaging preserves the weight of each shape, so $Y_N$ also lies in $L$. The only eigenvalues \eqref{eq:row15} there are $d$ and $2d$, with weights $1-d^{-2}$ and $d^{-2}$ by the first moment.

The first $N-1$ ports can have just two shapes,
\[
 Q=(d,\ldots,d),\qquad K=(d+1,d,\ldots,d,d-1).
\]
We claim that the $d$ eigenspace in $Y_N$ comes entirely from $Q$. To see this, fix either preceding shape $\kappa=Q,K$ and let $D_\kappa$ project onto the joint port conditions $(\kappa,L)$, with identity on $R$. These commute by one-box branching. The contraction with the Bell vector on $RO_N$ intertwines $U(d)$ and the permutations of the first $N-1$ ports. On the domain
\[
 (\mathbb C^d)^*\otimes V_L\otimes W_\kappa
\]
its image lies in $V_\kappa\otimes W_\kappa$. Consequently $D_\kappa P_N D_\kappa$ is zero except on the single copy of this latter representation, where it is a strictly positive scalar. More explicitly, the scalar on this copy is
\[
 \frac{\dim V_L}{d\dim V_\kappa}>0 ,
\]
since $\Tr_R P_N=I/d$ gives compression trace $\dim V_L\dim W_\kappa/d$ and the copy has dimension $\dim V_\kappa\dim W_\kappa$. Contributions from the two preceding shapes cannot cancel: projecting a vector in $\ker P_N$ onto the preceding shape keeps it in the kernel, and on the $L$ support that projection is exactly $D_\kappa$. Since $P_N$ commutes with the preceding shape projectors and $P_NY_N=0$, that copy is excluded in each preceding shape. For $\kappa=K=L-e_d$ this excludes eigenvalue $d$, and for $\kappa=Q=L-e_1$ it excludes $2d$. Thus $\rho_{N-1}$ has weight exactly $1-d^{-2}$ on $Q$.

Write $M=N-1=d^2$. Let $D$ project onto $Q$ on $M$ ports and $T$ onto $Q^-=(d,\ldots,d,d-1)$ on the first $M-1$. We have $D\le T$ by branching. Moreover
\[
 DP_M D=d^{-2}D .
\]
Indeed $V_Q$ is the one-dimensional determinant power, so compressing a matrix unit on the last port to $Q$ gives its normalized trace times the projector. This follows by averaging that matrix unit under collective rotations, which act by scalars on $Q$. Apply the identity to the matrix units in $P_M$. Since $P_M$ commutes with $T$, the squared norm of $(I-P_M)D$ gives
\[
 (I-P_M)D(I-P_M)\preceq(1-d^{-2})T .
\]
The left side has expectation $1-d^{-2}$ in $Y_M$ by the preceding paragraph and $P_MY_M=0$. Hence $\rho_{M-1}$ is supported entirely on $Q^-$. Indeed the upper bound forces $\Tr(TY_M)=1$, and $T$ on the first $M-1$ ports is unchanged by their permutation average.

\paragraph{The first row cannot grow.}
On $Q^-$ the only possibilities in \eqref{eq:row15} are $d+1,d-1$. These are also the only eigenvalues present at $m=2$, since $Y_2$ is supported on a Bell pair with the first port. More explicitly, \eqref{eq:row15} allows only $0,d+1,d-1$ at two ports and the kernel of $A_2$ is orthogonal to the range of $P_1$. The first moment fixes the same two weights at both ends of the interval $2\le m\le M-1$. Thus the third moments agree, and \eqref{eq:cubic15} forces $P_m A_{m-1}Y_m=0$ at every intervening step. Here each increment is $d\|P_m A_{m-1}Y_m^{1/2}\|_{\rm HS}^2$. The interval ends at $M-1$, so the two final extensions are not assumed to preserve the third moment.

For $v$ in the support of $Y_m$ it follows that
\[
 A_m v=A_{m-1}v,\qquad A_m^2v=A_{m-1}^2v .
\]
Inductively the spectrum on which $\rho_m$ is supported stays in $\{d-1,d+1\}$. Indeed $v$ belongs to the previous support tensored with the new port. Apply the two identities to the polynomial $(x-d)^2-1$, then average over permutations. Moreover the $d+1$ spectral component of $v$ is the very same vector before and after the extension, since it is given by $(A_{m-1}-(d-1)I)v/2$ in both cases. Its mass is $(1+1/d)/2$ by the first moment. This vector identity is essential: the old and new spectral projections need not commute. The old port shape projections do commute with the new port shape projections by branching, so the same vector obeys both shape restrictions.

At two ports this positive-weight component has first row of length two. If the preceding first row has length two, adding a box there makes the first row three and leaves every other row of length at most two. No row then has $\lambda_i=i+1$, as required for eigenvalue $d+1$. Thus this component retains a first row of length two at every step. Permutation averaging preserves this support condition. But $Q^-$ has first row $d\ge3$, a contradiction. For $d=3$ the endpoint is $(3,3,2)$ at eight ports, with eigenvalues $4,2$ as required. For $d=2$ its first row would still be two, so this final contradiction would disappear.
\end{proof}

\section{Eleven ports are necessary and sufficient for a qutrit}\label{sec:qutrit15}

The obstruction of Theorem~\ref{thm:strict15} is sharp in the next dimension. We give a short eight-round construction here. Section~\ref{sec:five17} groups several extensions together to obtain the optimal depth and certifies the lower bound. The construction uses three small positive matrices. Each redistributes probabilities among three possible ways of coupling the reference to the ports. Between these steps one can increase the row lengths without changing the relevant probability vector.

\begin{theorem}[An eight-round construction at the minimum port count]\label{thm:qutrit15}
For $b\ge8$ one has $N_b(3)=11$. Thus the minimum over all finite depths is eleven. Eight measurements suffice with this bank for every instrument with qutrit output, with the resource and all but the first measurement fixed.
\end{theorem}

\begin{proof}
We give eight links of the recursive criterion \eqref{eq:tree15}, working from the final choice backwards. Write $(\lambda,i)$ for the trace-one projector in which the ports have shape $\lambda$ and the total highest weight including $R$ is $\lambda-e_i$. We call $i$ the marked row. By the multiplicity-one rule used in \eqref{eq:row15}, states invariant under collective $U(3)$ and all port permutations are determined by the weights of these projectors. Each step extends the old state and then averages over all permutations of the enlarged bank, adding one round. An extension of a mixture can be the mixture of separate extensions of its terms.

\paragraph{Adding boxes outside the marked row.}
Suppose $\mu$ is obtained from $\lambda$ by adding boxes outside row $i$, with $(\lambda,i)$ and $(\mu,i)$ both allowed. The passage $(\lambda,i)\to(\mu,i)$ takes one step regardless of the number of boxes. Choose any path of successive box additions to $\mu$. On the full bank choose the normalized projector specifying the port shapes along this path, including $\lambda$ and $\mu$, and total weight $\mu-e_i$ including the reference. The projectors commute by successive branching and collective invariance. The joint space is nonzero by the ordinary and dual one-box rules.

To see the old marginal, suppose the last addition was in row $j\ne i$ and let $\kappa=\mu-e_j$. The preceding total weight has to be $\kappa-e_a$ for some $a$. Tensoring with the last port gives
\[
 \kappa-e_a+e_c=\mu-e_i=\kappa+e_j-e_i .
\]
As $j\ne i$, the only possibility is $a=i$, $c=j$. This argument uses the preceding port shape and final total weight, whose projectors commute with the preceding total-weight projectors. It need not condition the latter on the final port shape. Tracing the last port therefore leaves support on the required preceding total weight. Iterate this argument. The marginal on the old ports and reference is invariant under the old permutations and collective rotations, hence is exactly $(\lambda,i)$. Averaging the extension over all port permutations gives $(\mu,i)$ as claimed.

\paragraph{Changing the marked row.}
For $a=0,1,2$ use the shape
\[
 \lambda(a)=(2+a,1+a,a).
\]
Add one port and restrict to old shape $\lambda=\lambda(a)$ and new total weight $\lambda$ including $R$. This space has three coupling choices. Coupling $R$ first gives the three old weights $\lambda-e_i$. Coupling the new port first gives the three new port shapes $\lambda+e_j$, with new mark $j$. Each choice carries the same representation $V_\lambda\otimes W_\lambda$ of $U(3)$ and the old permutation group, so the change of basis acts only on a three-dimensional multiplicity space. All matrices on this space below are tensored with the trace-one identity on the common representation.

Here is the change of basis, derived from the Bell operator itself. In the old basis $A_m$ for $m=|\lambda|$ has diagonal $z=(4,2,0)+a(1,1,1)$, by \eqref{eq:row15}. On adding a port, $A_{m+1}$ has eigenvalues $x_j=z_j+1$ and is
\[
 \operatorname{diag}(z)+3ww^* .
\]
Indeed the range of the Bell projector on the new port and $R$ is one copy of the old port representation. Choose the phases to make $w_i\ge0$. The determinant identity
\[
 \frac{\prod_j(u-x_j)}{\prod_i(u-z_i)}
 =1-3\sum_i\frac{w_i^2}{u-z_i}
\]
gives $W=\operatorname{diag}(w_i^2)=\operatorname{diag}(1,2,5)/8$. Set
\[
 T_{ji}=\frac{3}{x_j-z_i},\qquad
 T=\begin{pmatrix}3&1&3/5\\-3&3&1\\-1&-3&3\end{pmatrix},
 \qquad W'=\operatorname{diag}(5,2,1)/8 .
\]
The rows of $(W')^{1/2}TW^{1/2}$ are the normalized eigenvectors, since their components are proportional to $w_i/(x_j-z_i)$ and $TWT^{\mathsf T}=(W')^{-1}$.

Given a positive matrix $X$, use $W^{-1/2}XW^{-1/2}$ on the multiplicity space. Its old and new weights are respectively
\begin{equation}\label{eq:transfer3d15}
 p_i=X_{ii}/W_{ii},\qquad
 q_j=W'_{jj}(TXT^{\mathsf T})_{jj}.
\end{equation}
Indeed tracing the new port preserves the probabilities of the old labels, while averaging the enlarged bank preserves those of the new labels. Invariance under the appropriate permutations and collective rotations then identifies both states. The matrices below have $\sum_i p_i=1$, so these are normalized positive extensions.

\paragraph{An exact certificate.}
Use successively
{\small
\begin{align*}
 X_0&=\frac1{12}\begin{pmatrix}1&-1&0\\-1&1&0\\0&0&0\end{pmatrix},&
 X_1&=\frac1{2880}\begin{pmatrix}75&-148&47\\-148&540&-180\\47&-180&75\end{pmatrix},&
 X_2&=\frac1{120}\begin{pmatrix}1&-3&0\\-3&18&-15\\0&-15&25\end{pmatrix}.
\end{align*}}
The first matrix is rank-one positive. The leading principal minors of $X_1$ and $X_2$ are
\[
 \left(\frac5{192},\frac{4649}{2073600},\frac{23}{1990656}\right),
 \qquad \left(\frac1{120},\frac1{1600},0\right)
\]
respectively. Thus $X_1$ is positive definite and $X_2$ has positive definite leading block and zero last Schur complement. Substitution in \eqref{eq:transfer3d15} gives the following successive distributions in row order.
\[
 \begin{array}{c|c|c}
 a & p & q\\ \hline
 0 &(2/3,1/3,0)&(5/24,3/4,1/24)\\
 1 &(5/24,3/4,1/24)&(1/15,3/5,1/3)\\
 2 &(1/15,3/5,1/3)&(0,1/3,2/3)
 \end{array}
\]

Start at the single Bell pair and add a mixed port. After permutation averaging the two shapes $(2,0,0)$ and $(1,1,0)$ have weights $2/3,1/3$ by their dimensions, since the two ports alone are maximally mixed. The marks are $1,2$ respectively, as the total weight is that of the spectator port. Add a box outside each mark to reach $\lambda(0)=(2,1,0)$. These are the first two links. Apply $X_0$ and then enlarge each resulting $\lambda(0)+e_j$ to $\lambda(1)$ by adding one box in each of the two other rows in a single step. Repeat with $X_1$ to reach $\lambda(2)$. After $X_2$ the only shapes with positive weight are $(4,4,2)$ marked in row two and $(4,3,3)$ marked in row three. Add one box outside each mark to reach $(4,4,3)$. In total the bank sizes are
\[
 1,\quad 2,\quad 3,\quad 4,\quad 6,\quad 7,\quad 9,\quad 10,\quad 11 .
\]
At the last shape the two total weights are $(4,3,3)$ and $(4,4,2)$, of dimensions $3$ and $6$ respectively. The achieved ratio $1:2$ is therefore exactly that for $\tau_3$ times the normalized port projector of shape $(4,4,3)$. This verifies the product condition. The rational arithmetic for the three changes of basis, the intervening paths and the final dimensions can be checked by the qutrit script appended to the source. Lemma~\ref{lem:tree15} gives the eight measurements and Theorem~\ref{thm:strict15} gives the lower bound.
\end{proof}

\subsection{An exact test with matrix blocks of order at most the output dimension}\label{sec:flow15}

The three matrices above were chosen in a reduction of \eqref{eq:chain15} that also applies in arbitrary dimension. In particular the required matrix order can be bounded independently of the bank size.

\begin{proposition}[Reduction to the row choices]\label{prop:flow15}
For fixed $d$, existence of a transmitting circuit at some finite depth with $N$ ports is equivalent to a real semidefinite feasibility problem with rational coefficients, $O_d(N^d)$ scalar variables and positive semidefinite blocks of order at most $d$.
\end{proposition}
\begin{proof}
Average the entire chain under collective $U(d)$, and each $Y_{m+1}$ under permutations of the first $m$ ports. These averages preserve all the links. Use masses for $(\lambda,i)$, in the notation of the qutrit proof, at every partition $\lambda$ of $m\le N$ with at most $d$ rows. The initial mass is one at $((1,0,\ldots,0),1)$. At the last level impose
\[
 p_{\lambda i}=b_\lambda\frac{\dim V_{\lambda-e_i}}{d\dim V_\lambda},
 \qquad b_\lambda\ge0,\qquad \sum_\lambda b_\lambda=1 .
\]
This is precisely the condition of a product with the mixed reference. The dimensions can be evaluated by the Weyl product formula.

For each earlier $\lambda$, let $I,J$ be the sets of indices permitting, respectively, subtraction and addition of one unit while keeping weakly decreasing entries. Subtraction allows a negative last entry. Put $z_i=d+\lambda_i-i$ for $i\in I$ and $x_j=d+\lambda_j-j+1$ for $j\in J$. For a fixed old shape $\lambda$, the total weight after adding the port and reference is $\lambda-e_i+e_j$. There are two types of contributions to the masses.
\begin{enumerate}
\item If $i\ne j$ and the total weight is weakly decreasing, both couplings are unique. Assign an arbitrary nonnegative amount to the passage from $(\lambda,i)$ to $(\lambda+e_j,i)$. Here $i\in I$, $j\in J$.
\item For total weight $\lambda$ itself, use one real positive semidefinite matrix $X$ indexed by $I$. Its contributions to $(\lambda,i)$ on the old side and $(\lambda+e_j,j)$ on the new side are given by \eqref{eq:transfer3d15}, now with
\[
 T_{ji}=\frac{d}{x_j-z_i},\qquad
 W_{ii}=-\frac{\prod_{j\in J}(z_i-x_j)}
                 {d\prod_{h\in I\setminus\{i\}}(z_i-z_h)},\qquad
 W'_{jj}=\bigg(\sum_{i\in I}T_{ji}^2W_{ii}\bigg)^{-1}.
\]
Indeed $I,J$ are the last and first positions of the constant runs of $\lambda$. Their two lists of eigenvalues strictly interlace, starting with an $x_j$ at the top. Hence all denominators are nonzero and all weights positive. The same rank-one determinant and eigenvector calculation as above gives these coefficients.
\end{enumerate}
At each link require the contributions on each side to sum to the prescribed masses at that level. These linear equations are necessary since the old permutation type and total unitary type decompose the invariant extension into exactly the blocks just described. Real parts suffice because the change of basis is real. Conversely each listed block, tensored with the normalized identity on its representation, gives a positive summand of the extension. The two sets of masses identify its summed old marginal and its summed permutation average by invariance. Thus all the links hold. There are $O_d(N^d)$ shapes up to size $N$ and at most $d$ choices in a coupling block.
\end{proof}

\section{A feasibility test with a prescribed round budget}
The chain in Corollary~\ref{cor:chain15} can increase depth. We give a separate formulation that preserves the budget. Different histories reaching the same number of surviving ports must be kept separate unless their continuations are compatible.

\begin{proposition}[Size histories]\label{prop:histories}
For fixed $d$ and fixed $b$, transmission in at most $b$ rounds admits a rational semidefinite formulation of size polynomial in $N$. This is a bound on the description size, with no claim about polynomial time for exact semidefinite feasibility.
\end{proposition}
\begin{proof}
Use a node for each weakly decreasing history $h=(N,n_1,\ldots,n_r)$ with $0\le r\le b$ and positive entries. Write $n$ for the last size. The subnormalized node matrix $X_h$ on $R$ and $n$ ports is invariant under port permutations. Set $X_{(N)}=\tau_d\otimes\Sigma$ with $\Sigma$ a permutation-invariant density matrix. For each child $hm$ with $1\le m\le n$ introduce a positive $Y_{h,m}$ invariant under separate permutations of the first $m$ and last $n-m$ ports. Require
\[
 X_h=\sum_{m\le n}\mathcal T_n(Y_{h,m}),\qquad
 X_{hm}=\Tr_{m+1,\ldots,n}Y_{h,m}.
\]
At $r=b$ require membership in $\mathcal C_0$. To see necessity, take an invariant node in $\mathcal C_{b-r}$, relabel each retained subset first, average within both groups and sum terms of equal retained size. The new marginal is in the required cone by convexity and permutation covariance. The full permutation averages sum back to the original node. Induction constructs the entire tree. Conversely, expand each average as a sum over permutations. Each term has a retained marginal proportional to a relabeling of the specified child, proving sufficiency by upwards induction. In particular no splitting of a child's state among distinct parents is required.

There are $O_b(N^b)$ nodes. We spell out the regular representation reduction \cite{symmetry}. The invariant matrix algebra for a split $(m,n-m)$ has an orbit basis of zero-one matrices. A pair of basis strings is classified by its reference pair and the counts of the $d^2$ ordered letter pairs within each group. The algebra dimension is
\[
 d^2\binom{m+d^2-1}{d^2-1}\binom{n-m+d^2-1}{d^2-1}.
\]
For a Hermitian invariant $Y$, positivity is equivalent to positive semidefiniteness of $[\Tr(E_i^*YE_j)]_{ij}$ in this basis. Indeed a negative spectral projection would itself be in the algebra and give a negative quadratic form. Entrywise real parts suffice throughout since the constraints are real and the Bell vector is real. Traces of basis products are integer counts, partial traces are integer maps in these bases, and permutation averages have rational coefficients with denominators dividing $N!$. All counts have polynomial bit length, proving the bound.
\end{proof}

\section{Five rounds are optimal on eleven qutrit ports}\label{sec:five17}

Several ports can be added in a single extension in \eqref{eq:tree15}. The new ports can carry correlations that are lost if one averages over the whole bank after each addition. We retain these correlations by changing the order in which the reference and a group of ports are coupled.

\begin{theorem}[Depth at the minimum qutrit bank size]\label{thm:five17}
For a consumed three-level input, $N_b(3)=11$ for $b\ge5$ and $N_b(3)\ge12$ for $b\le4$. The five-round realization works for every finite instrument with qutrit output by changing only the first measurement.
\end{theorem}

We give a finite calculation over the rationals. The tables specify all input data. The Python block marked \texttt{qutrit5} in the source verifies both calculations with the standard library.

\paragraph{Allowed labels.}
Use the notation $(\lambda,i)$ from Theorem~\ref{thm:qutrit15}, with the rows numbered from one. The shape of the ports is $\lambda$ and the total highest weight is $\lambda-e_i$. We use only labels for which both are partitions with at most three rows. To see why, put $A_P=3\sum_{p\in P}\Phi_{RO_p}$. Every state in $\mathcal C_b(P)$ is supported on its range. This holds for the Bell ray and passes to positive extensions since $A_P\succeq A_S$ for $S\subseteq P$. The omitted total weights have last entry $-1$ and are exactly the zero eigenspaces in \eqref{eq:row15}. At a product root one also needs $\lambda_3\ge1$, since a product with the mixed reference gives positive weight to the forbidden component if $\lambda_3=0$.

Write $h(\lambda)=h_3(\lambda)=\dim V_\lambda=\prod_{i<j\le3}(\lambda_i-\lambda_j+j-i)/(j-i)$. Let $g_\mu$ denote the vector of masses on $n$ ports from one round of selection with spectator shape $\mu\vdash n-1$. Let $q_\lambda$ denote the vector from the mixed reference times the normalized projector of port shape $\lambda$. Their only entries are
\begin{equation}\label{eq:ends17}
 g_\mu(\mu+e_i,i)=\frac{h(\mu+e_i)}{3h(\mu)},\qquad
 q_\lambda(\lambda,i)=\frac{h(\lambda-e_i)}{3h(\lambda)}
\end{equation}
at allowed labels, with $\lambda_3\ge1$ in the second formula. For the first formula, a Bell pair is invariant, so the total weight is $\mu$. The added port alone is maximally mixed and independent of the spectators. The ordinary one-box rule gives the first dimension ratio, and the dual rule applied to the product gives the second. A normalized member of $\mathcal C_1$ is a mixture of a Bell pair at one port and an independent spectator state. Its label masses are therefore a convex combination of the first vectors, by averaging the spectators.

\paragraph{One extension from $m$ to $n$ ports.}
Fix the old shape $a\vdash m$ and the new total weight $b\vdash n-1$. Both commute with the old and new label projectors. In fact the old shape is central for the old permutations and the new total type is central for the collective action including $R$. Both scores commute with these actions. Thus there are no cross terms between distinct $(a,b)$ blocks, even for an unsymmetrized extension. On the allowed old space the old total type is polynomial, and tensoring with $s$ defining factors yields only partitions $b$ of size $n-1$. Conversely all possible such couplings occur among the paths below. The old and new marks themselves need not commute. Put $s=n-m$. Use
$(\C^3)^*\simeq\bigwedge^2\C^3\otimes\det^{-1}$
to represent the reference by two antisymmetric factors, removing the common determinant shift in the calculation. The multiplicity space before antisymmetrization has a basis of paths adding $s+2$ boxes from $a$ to $b+(1,1,1)$. This is the Young basis from successive branching, with a fixed initial tableau of shape $a$. The initial permutation and final unitary representations are spectators. Initially put the reference pair first among the added boxes. If its boxes occupy the two rows other than $i$, the old label is $(a,i)$. After moving the pair to the end, if its boxes occupy the rows other than $j$, the new label is $(b+e_j,j)$.

For precision we specify the rational form of the basis. A path $p$ lists the row indices, and $c_k$ is the column minus row of its $k$th added box. In Young's seminormal form \cite{mathas17,young}, the adjacent transposition at $k$ acts by
\[
 e_p\longmapsto t e_p+(1+t)e_{p'},\qquad
 t=1/(c_{k+1}-c_k),
\]
where $p'$ exchanges these two additions and an invalid path contributes zero. The path vectors are orthogonal, with squared norms up to common scale
\[
 w_p=\prod_{u<v,\ p_u>p_v}\frac{c_v-c_u+1}{c_v-c_u-1}.
\]
Indeed, for a valid exchange the ratio $w_{p'}/w_p$ is $(1-t)/(1+t)$, which makes the transposition self-adjoint. The path graph is connected since linear extensions of a finite partial order are connected under adjacent exchanges of incomparable elements.

\paragraph{Reducing the number of paths.}
Divide the $s$ new ports into three consecutive groups of sizes $\lfloor(s+2)/3\rfloor,\lfloor(s+1)/3\rfloor,\lfloor s/3\rfloor$. We use vectors invariant under permutations within each group. This restriction suffices also for testing positivity of any difference of new and old scores on the allowed old support. The compressed difference commutes with the whole permutation group of the $s$ new ports. A negative eigenspace would contain an irreducible permutation type with at most three rows and hence a nonzero vector invariant under the three groups. Indeed the old support projection acts trivially on the new factors. Compression by it therefore preserves permutation symmetry, and the permutation representation on those factors is a sum of types with at most three rows. For $s=1,2$ the empty groups impose no conditions.

Here is a justification of the last assertion. The span of words with the three indicated letter counts is the permutation module on cosets of the subgroup. By Schur--Weyl duality it contains every permutation type with at most three rows. Indeed in the corresponding unitary representation one reaches the balanced weight from the highest weight by moving units from a largest coordinate to a smallest until the gap is at most one, then permuting coordinates. Each move is possible by the two-coordinate $\mathfrak{sl}_2$ string rule at positive weight. An equivariant surjection from the permutation module onto this type sends the initial coset to a nonzero invariant vector.

The following instructions construct the matrices for both certificates.
\begin{enumerate}
\item List the paths in lexicographic order. Keep distinct initial rows with omitted row $i$ for which $a-e_i$ is a partition. Require each subsequent group to add a horizontal strip, meaning no repeated column within the group. Form one column per distinct key consisting of $i$ and the three shapes after successive groups, in order of first occurrence. In this column each path of the key has coefficient $D+1$ if $p_1<p_2$ and $1-D$ otherwise, where $D=|c_2-c_1|$. All other coefficients are zero.
\item Move the reference to the end, using the exchanges at $k+1$ then $k$ for $k=1,\ldots,s$. Let $V$ be the resulting matrix of columns. For $j=1,2,3$ form
\[
 M_j=\sum_{p\,\mathrm{omitting}\ j\,\mathrm{at\ the\ end}} w_p V_{p,:}^{\mathsf T}V_{p,:},
 \qquad G=\sum_j M_j .
\]
Here $G$ is positive diagonal. Let $G_i$ retain its entries with old mark $i$ and set all other entries to zero.
\end{enumerate}
For the first instruction the displayed pair of coefficients is the antisymmetric eigenvector of the initial exchange. For a group, the symmetric eigenvector has equal coefficients on paths related by a valid adjacent swap. These swaps connect all orders of the strip. A repeated column forces zero since vertically adjacent boxes can then be consecutive in some order, with transposition eigenvalue $-1$. Thus the columns span the specified invariant space, and are orthogonal before the moves by their disjoint supports. Unitarity preserves this property. The intermediate paths during the moves are unrestricted: imposing the old mark or strip tests again after a swap would lose terms. At the end the pair is antisymmetric, so equal last rows have zero coefficient. Different omitted rows give orthogonal final label spaces. Since the forms are real symmetric, positivity on real vectors implies positivity on complex vectors by separating real and imaginary parts.

For any nonzero real column vector $v$ the extension has old and new masses
\begin{equation}\label{eq:ray17}
 P_v(a,i)=\frac{v^{\mathsf T}G_i v}{v^{\mathsf T}Gv},\qquad
 Q_v(b+e_j,j)=\frac{v^{\mathsf T}M_j v}{v^{\mathsf T}Gv}.
\end{equation}
Indeed, use the normalized projector of this vector in the multiplicity space tensored with normalized identities on the spectator representations. The old marginal is invariant under permutations of the old ports and collective rotations. Averaging the extension over all $n$ ports gives the new invariant state. Thus the masses specify both required states, as in Proposition~\ref{prop:flow15}.

\paragraph{Five rounds suffice.}
Use the successive bank sizes $1,2,3,4,8,11$. In the next table a string such as $210$ means $(2,1,0)$. Each triple $a,b,v$ specifies one transition by \eqref{eq:ray17}, with $m=|a|$ and $n=|b|+1$.
\begin{center}
\begingroup\small\ttfamily
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{\qquad}lll@{}}
\toprule
$a$ & $b$ & $v$ & $a$ & $b$ & $v$ \\
\midrule
110 & 200 & 1 & 332 & 532 & -3 -3 -3 -1 -1 -1 \\
200 & 110 & 1 & 422 & 433 & 0 1 -3 -2 1 \\
210 & 111 & 1 & 422 & 442 & 0 -3 1 -3 1 \\
210 & 210 & -2 -3 & 422 & 541 & 1 0 0 \\
210 & 210 & -1 -3 & 422 & 631 & 1 0 0 \\
210 & 300 & 1 & 431 & 433 & 0 4 0 5 -1 -1 \\
211 & 331 & 2 2 -1 0 3 & 431 & 442 & -3 -3 -3 -2 -2 -2 0 0 0 \\
211 & 331 & 5 5 -2 0 10 & 431 & 532 & -10 4 2 -8 -8 3 1 3 1 0 -1 0 \\
211 & 430 & 1 0 0 & 431 & 532 & -3 0 1 -2 -2 0 1 0 1 0 0 0 \\
220 & 421 & 10 10 -1 -1 -2 -2 1 & 431 & 622 & 1 0 0 \\
310 & 322 & 1 3 0 -1 -1 & 521 & 442 & 1 0 0 \\
332 & 442 & 0 3 3 1 1 & & & \\
\bottomrule
\end{tabular}
\endgroup
\end{center}
For example at $a=b=210$, $v=(-1,-3)$ gives old row masses $(9,2,0)/11$ and new masses $(245,450,9)/704$ in row order.

Use a separate coordinate for each allowed label at each bank size. Form the columns
\[
 g_{100},\quad -q_\lambda\quad (\lambda=632,533,542,443),\quad
 Q_v-P_v\quad\text{for the 23 listed triples}.
\]
Require their weighted sum to be zero and the four product coefficients to sum to one. Rational elimination gives a consistent system of column rank $28$. The coefficient of $g_{100}$ is one and the least coefficient is
\[
 \frac{56503559943644342137506}{364325436747966558143593535}>\frac1{6500}.
\]
One can check this by appending the normalization row, reducing the augmented matrix with right side zero except for that row, and reading the last column. The equations identify the sum of new masses at each size with the old masses required for the next extension. Consequently these positive combinations give five links of \eqref{eq:tree15}, ending at a product mean. More explicitly, summing all coordinates of any one size shows that its incoming and outgoing weights agree. Thus each link has total weight one. At each size the two invariant states agree because their full lists of masses agree. Averaging each extension over the enlarged port set is a sum of positive relabelings with the required retained marginals, exactly as in \eqref{eq:tree15}.

\paragraph{Four rounds fail.}
For each displayed pair of depth $r$ and size $n$, let $Z_{r,n}$ be scalar on each label with the integer scores below. Order labels by increasing $(\lambda_2,\lambda_3,i)$ lexicographically. At $n=11$ list only shapes with $\lambda_3\ge1$ and give the remaining allowed labels score $10^9$.
\begin{center}
\begingroup\footnotesize\ttfamily
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrp{0.885\linewidth}@{}}
\toprule
$r$&$n$&\normalfont Scores in label order \\
\midrule
1&2&\raggedright 1636 -3198 \tabularnewline
1&3&\raggedright 3056 1278 -3765 -10000 \tabularnewline
1&4&\raggedright 4466 2485 -3486 24 -10000 -1116 \tabularnewline
1&5&\raggedright 6020 4150 -3509 2558 -10000 2406 -1214 -1702 -10000 \tabularnewline
1&6&\raggedright 6889 5442 -3509 4458 -10000 4457 -1726 2142 -1700 -10000 -5166 780 \tabularnewline
1&7&\raggedright 7889 6509 -3405 5783 -10000 5178 -1160 4458 -1697 -10000 2068 -5529 4547 265 -230 -10000 \tabularnewline
1&8&\raggedright 8886 7889 -3560 1896 -10000 6889 -1003 5752 -1613 -10000 754 -4558 6020 822 4483 574 -10000 -1434 -4558 2687 \tabularnewline
\midrule
2&2&\raggedright 2138 -3174 \tabularnewline
2&3&\raggedright 3148 1660 -3174 -9976 \tabularnewline
2&4&\raggedright 5059 3148 -3174 1660 -9976 -820 \tabularnewline
2&5&\raggedright 6977 5059 -3174 3444 -9976 3081 -839 -1079 -9976 \tabularnewline
2&6&\raggedright 8109 6581 -3174 5175 -9976 4667 -824 3081 -1081 -9976 -4589 1025 \tabularnewline
2&7&\raggedright 8572 8109 -3174 6778 -9976 6473 -820 4491 -1091 -9976 3392 -5125 4491 1029 966 -9976 \tabularnewline
2&8&\raggedright 8920 7913 -3174 6913 -9976 7325 -668 6044 -1062 -9976 4491 -5141 6044 1103 4572 934 -9976 966 -5141 2707 \tabularnewline
2&9&\raggedright 9186 8911 -3174 7913 -9976 7913 -603 6913 -978 -9976 6044 -4534 6913 1240 6044 846 -9976 5175 804 -4534 -3209 6991 3268 2712 -9976 \tabularnewline
\bottomrule
\end{tabular}
\endgroup
\end{center}
\begin{center}
\begingroup\footnotesize\ttfamily
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrp{0.885\linewidth}@{}}
\toprule
$r$&$n$&\normalfont Scores in label order (continued) \\
\midrule
3&2&\raggedright 4671 2508 \tabularnewline
3&3&\raggedright 5079 2162 2343 -9271 \tabularnewline
3&4&\raggedright 5881 4339 -3149 2162 -9271 1563 \tabularnewline
3&5&\raggedright 7879 5410 -3149 3958 -9951 3173 879 -682 -9951 \tabularnewline
3&6&\raggedright 7345 7002 127 5592 -9951 5083 416 3615 -708 -9951 -4509 1853 \tabularnewline
3&7&\raggedright 8552 8921 -3149 7734 -9951 7737 -287 5348 -795 -9951 3468 -4522 5083 1584 1380 -9951 \tabularnewline
3&8&\raggedright 8932 9610 -3149 8757 -8832 9012 -371 7190 -795 -9271 5507 -4509 7823 1555 5201 1369 -9731 1050 -4565 3084 \tabularnewline
3&9&\raggedright 9026 8946 5348 9388 -9951 9640 1610 8949 -643 -9951 7879 -4509 8134 1869 7179 1386 -9951 5345 1054 -4509 -1635 7002 3520 3084 -9271 \tabularnewline
3&10&\raggedright 10000 9230 10000 9818 -8832 9666 1628 9490 -273 -9951 8716 -4509 9699 2765 8140 1552 -9951 7201 1128 -4509 5199 -1635 8134 3520 7015 3360 -9951 3084 -4509 5492 \tabularnewline
\midrule
4&11&\raggedright 10000 -8808 10000 5611 -6539 10000 -3157 10000 6960 -8808 9885 2555 -4485 7904 -1610 9177 7265 -8808 7972 3913 -4485 3109 -1591 8044 -9246 \tabularnewline
\bottomrule
\end{tabular}
\endgroup
\end{center}

The score table is read from the smaller retained bank to the larger bank. The size ranges $2\ldots8$, $2\ldots9$, $2\ldots10$ and $\{11\}$ cover every chain of proper reductions from eleven ports in four rounds, including early stopping as explained below. A single score is used for every history at the same size and depth. The integer checks are as follows.
\begin{enumerate}
\item When $r=1$ or $n=2$, the score paired with each $g_\mu$ in \eqref{eq:ends17} is positive. The score $Z_{4,11}$ paired with each allowed $q_\lambda$ is negative.
\item For every listed $(r,n)$ with $r>1$, every $2\le m<n$ and every nonempty block $a,b$ as above, check positive definiteness of
\begin{equation}\label{eq:dual17}
 \sum_j Z_{r,n}(b+e_j,j)M_j-
 \sum_i Z_{r-1,m}(a,i)G_i .
\end{equation}
Terms with zero matrices are omitted. There are $2340$ tests, the largest of order $24$. To verify, for each matrix $C$ in \eqref{eq:dual17} check $C_{11}>0$ and replace it by $(C_{jk}-C_{j1}C_{1k}/C_{11})_{j,k>1}$ until empty. All pivots are positive. The checks use no spectral tolerance. The numbers of blocks at $r=2,3,4$ are respectively $666,1079,595$. Over the endpoint tests the minimum selection score is $24$ and the maximum product score is $-73/3$.
\end{enumerate}

To conclude, every state in $\mathcal C_r([n])$ has nonnegative score $Z_{r,n}$ at the listed pairs. For $r=1$ this is the first check. On two ports every depth reduces to one round by expanding terms retaining both ports. For $r>1$ and $n>2$ expand any terms retaining all ports until a proper subset is reached, padding shorter branches using the nesting of the cones. A singleton can be enlarged to two ports since the Bell ray factors from the remaining systems. Each term now has a marginal on $m$ ports in $\mathcal C_{r-1}([m])$ up to relabeling, and is supported on the corresponding allowed old subspace. The new score is at least the old one by \eqref{eq:dual17} and the invariant-space argument. This proves the induction for arbitrary mixtures and arbitrary choices of subsets. The negative score of every product root contradicts the depth-four requirement. Lemma~\ref{lem:tree15} and Theorem~\ref{thm:strict15} complete the proof of Theorem~\ref{thm:five17}.

\paragraph{A reverse calculation from the tables.}
One can verify the forms without propagating any old column forward. Generate paths by deleting boxes from the final shape, and obtain their metric by adjacent exchanges starting at the sorted path with norm one. Construct all final columns $u$ by the same strip rule with the three groups first and the antisymmetric pair last, without any restriction on the old mark. These orthogonal columns span the final invariant subspace by the same strip argument. Write $H=\operatorname{diag}(w_p)$, $B$ for the old columns and $U$ for the product of the moving exchanges. Pull $Hu$ back through the transposed exchanges in reverse order and set $z_u=B^{\mathsf T}U^{\mathsf T}Hu$. Orthogonal projection gives
\[
 M_j=\sum_{u\ \mathrm{with\ final\ mark}\ j}
 \frac{z_u z_u^{\mathsf T}}{u^{\mathsf T}Hu},
 \qquad \sum_j M_j=B^{\mathsf T}HB .
\]
The second implementation checks this Gram identity, clears positive denominators and verifies all $8576$ leading principal minors by fraction-free elimination. For the five-link construction it fixes the initial weight to one, solves the normal equations over the rationals, and substitutes into every original balance equation, including final normalization. These checks use the same representation-theoretic reduction but different matrix and elimination algorithms.

\section{Discussion}
The qubit and qutrit minima are attained by finite protocols. The depth needed to reach them differs, and the proof that ten qutrit ports fail excludes every finite depth at once. For $d\ge4$ it remains open whether $d^2+2$ ports suffice. The rational block test addresses that question without first fixing the depth. A grouped extension is needed to optimize depth itself. The exact value on a qutrit with fewer than five rounds also remains open for depths two through four.

\paragraph{Data and code availability.}
The tables give rational certificates. The source contains four extraction commands after the document. The checks \texttt{qubit} and \texttt{eight} use Python and SymPy. The check \texttt{qutrit5} uses Python 3.10 or later with only the standard library. The additional \texttt{reverse} check uses only the Python 3.10+ standard library and reads the tables directly from this \LaTeX{} file, ignoring the appended programs. Run the commands in the source directory with assertions enabled. The computation tests feasibility and separation on the stated blocks without floating-point comparisons.

\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (Grant No.~12571003).

\end{document}